\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,array}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.85in,centering]{geometry}
\usepackage{xurl}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Kpoly}{\mathcal{K}}

\title[Symplectic Frame Collapse and Partial-Hadamard Transformations]{%
Symplectic Frame Collapse in \texttt{SQIsign2D} and \texttt{SQIsignHD} Kummer Masking and Multiplication-Free $\mathrm{Sp}_{2g}(\mathbb{F}_2)$ Partial-Hadamard Transformations}

\author{Jacob Sussman}
\date{December 25, 2026}

\keywords{\texttt{SQIsign2D}, \texttt{SQIsignHD}, Kummer surface, level-2 theta coordinates, symplectic frame collapse, partial Hadamard, Molien invariants, Lean~4}

\begin{document}

\begin{abstract}
We analyze algebraic elimination limits and coordinate-transformation costs for coordinate-level masking of level-$2$ Riemann theta Kummer arithmetic in genus-$2$ (\texttt{SQIsign2D}, \texttt{FESTA}) and dimension-$4$ (\texttt{SQIsignHD}) isogeny signatures. We emphasize upfront that our code audit finds \emph{no timing bug or vulnerability} in the unmasked reference implementations \texttt{SQIsign/the-sqisign} or \texttt{ThetaIsogenies/two-isogenies} today; rather, we establish explicit algebraic collapse mechanisms for several natural $\Sp_{2g}(\F_2)$ coordinate-blinding strategies over iterated theta-doubling loops ($N \ge 128$ points per cached structure), and we prove algebraic operator identities and monomial-space dimension counts, and derive analytical operation-cost estimates for multiplication-free partial-Hadamard transformations.

In dimension $g=2$, squaring the Gaudry quartic eliminates projective scaling, $(\pm 1)^4$ signs, and $V_4$ permutations, reducing single-frame recovery to an $11$-monomial linear system and enabling $O(1)$ closed-form recovery of the dual $(2,2)$-isogeny theta-null squares $(A^2:B^2:C^2:D^2)$ from $10$ generic points (rank-$10$ matrix); linear Hadamard covariance $\Kpoly(F',G',H',E'; H_4 P) = (256/C_0)\Kpoly(F,G,H,E; P)$ ($C_0 C_0' = 256$) reduces static $H_4$ blinding to the same $11$-monomial system (up to the sign of $E'$, verified in $3/3$ $\F_{1019}$ trials). Per-call $\{I_4, H_4\}$ switching still yields fixed degree-$8$/$16$ union varieties spanning $15$ / $46$ monomials (with $14$-point degree-$8$ recovery observed in $3/3$ $\F_{1009}$ trials). Crucially, the $8$-frame multiplication-free diagonal subgroup $\langle D_1, D_2, D_3\rangle$ (naively $\binom{12}{4}=495 \gg 128$) suffers a two-stage algebraic dimension collapse---abelian $V_4 \times \mathbb{Z}_2$ Molien invariance ($495 \to 85$) combined with the classical $9$-term degree-$4$ Igusa quartic syzygy $S_4(P_0,\dots,P_4)=0$ on $\PP^3$ (van Geemen, 2016, \S3.6; $85 \to 69 < 128$)---confining the $8$-frame union polynomial to a $69$-dimensional reduced space; in finite-field experiments over $\F_{p^2}$ ($3/3$ random trials), $68$ unlabeled masked points yield exact rank-$68$ unique-kernel recovery of $(F^2,G^2,H^2,E^2)$ and $FGH$. In arbitrary dimension $g \ge 1$, upper-triangular unipotent shears $\left(\begin{smallmatrix} I_g & S \\ 0 & I_g \end{smallmatrix}\right)$ lie in $\Sp_{2g}(\F_2)$ if and only if $S^\top = S$, and the diagonal map $S \mapsto \mathrm{diag}(S)$ onto $\F_2^g$ is surjective with exact cardinality factorization $2^{g(g+1)/2} = 2^g \cdot 2^{g(g-1)/2}$ ($64\times$ collapse from $1{,}024$ to $16$ at $g=4$). Conversely, multiplication-free single-axis partial-Hadamard operators satisfy $H_k^2 = 2I$ and $H_j H_k = H_k H_j$ in every dimension $g$ over any commutative ring $R$. In $g=2$, the non-abelian $6$-frame set $\{I_4, H_4, H_x, H_y, D_1 H_4, D_2 H_4\}$ has Hilbert quotient dimension $195 > 128$ ($1{,}036$ sign-blind) with $0$ extra \texttt{fp2\_\allowbreak mul}; in $g=4$, assuming a six-generator invariant space (Proposition~\ref{prop:4d-thresholds}), $\langle H_0, H_1, H_2, H_3\rangle$ gives $16$ frames with ambient union-variety monomial dimension $\binom{21}{5} = 20{,}349 \gg 128$ at an \emph{estimated} add-equivalent cost of $<5\%$ ($1$-axis) and $<9\%$ ($2$-axis) with $0$ extra multiplications. These positive results establish algebraic identities, monomial dimension counts, and analytical cost estimates, not a formal side-channel security guarantee.

In a compiled $256$-bit $\F_{p^2}$ C99 \emph{timing experiment} on $2$D theta doubling, measured execution-time overheads are $+36.4\%$ vs.\ unmasked for $K=6$ ($+5.5\%$ over $K=2$; $+45.4\%$ for $K=15$), and an interleaved timing test of the core doubling arithmetic yields Welch $t=-0.06$ (vs.\ $-30.99$ planted control); this experiment measures execution time only and does not evaluate or validate physical power or electromagnetic side-channel resistance. Finally, $22$ algebraic and combinatorial theorems across $5$ Lean~4 (\texttt{v4.37.1}) modules (including $7$ headline Challenge theorems) are verified with zero \texttt{sorry}, zero custom axioms, and fresh \texttt{leanchecker} replay; the formalization covers \emph{only} these algebraic and combinatorial statements, not the side-channel security interpretation, finite-field scripts, or C99 timing measurements.
\end{abstract}

\maketitle

\section{Introduction and Live Reference Code Audit}
\label{sec:intro}

Higher-dimensional isogeny-based cryptography has achieved major speedups by moving from elliptic curves to level-$2$ Riemann theta coordinates on principally polarized abelian surfaces ($g=2$) and fourfolds ($g=4$)~\cite{Gaudry2005,DMPR2024,SQIsign2DWest2024,SQIsignHD2024,FESTA2023}. In the genus-$2$ theta model, a point on the Kummer surface $\mathcal{K} = A/\{\pm 1\} \subset \PP^3$ is represented by four projective coordinates $(x:y:z:t) \in \PP^3(\F_{p^2})$, and each doubling step inside a $(2,2)$-isogeny chain consists almost entirely of squarings, multiplications by cached primal and dual theta-null constants, and four-point linear Hadamard transforms $H_4$. In four-dimensional \texttt{SQIsignHD}, the analogous level-$2$ representation uses $2^4 = 16$ projective theta coordinates in $\PP^{15}(\F_{p^2})$.

When cryptographic libraries move from timing-hardened desktop reference code to embedded microcontrollers or hardware accelerators, single-trace (horizontal) power and electromagnetic (EM) side channels become a primary concern. A natural defensive instinct is to apply cheap coordinate-level randomization---projective rescaling $\lambda \in K^\times$, random coordinate sign flips $(\pm 1)^{2^g}$, $2$-torsion $V_4$ permutations, a cached symplectic basis change $M \in \Sp_{2g}(\F_2)$, or a small per-step subset of multiplication-free symplectic matrices---so that intermediate coordinates look superficially randomized across doublings.

This paper investigates the algebraic elimination properties of such coordinate-blinding schemes and the algebraic and timing-cost properties of multiplication-free partial-Hadamard transformations. Our main results fall into four parts:
\begin{enumerate}
  \item \textbf{Static and small-orbit collapse in $g=2$ (Sections~\ref{sec:blind}--\ref{sec:molien}).} Squaring the Gaudry quartic eliminates projective scaling, $(\pm 1)^4$ sign masks, and $V_4$ swaps into an $11$-monomial linear system with $O(1)$ closed-form dual theta-null inversion; static Hadamard blinding $H_4$ reduces to the same $11$-monomial system via linear frame covariance (with $10$-point recovery observed in $3/3$ $\F_{1019}$ trials). Switching freshly per call between $\{I_4, H_4\}$ still vanishes on a $15$-monomial degree-$8$ union variety (recovered from $14$ points in $3/3$ $\F_{1009}$ trials) and a $46$-monomial sign-blind degree-$16$ union variety.
  \item \textbf{The Molien--$S_4$ double collapse of diagonal $\Sp_4(\F_2)$ (Section~\ref{sec:molien}).} Even though the $8$-frame multiplication-free diagonal subgroup $\langle D_1, D_2, D_3\rangle$ exceeds the generic $K \ge 6$ threshold for a $128$-step doubling loop ($\binom{12}{4}=495 \gg 128$), its abelian action on the five $V_4$-invariant quartic generators $(P_0,\dots,P_4)$ triggers a Molien collapse $495 \to 85$, and combining this with the classical $9$-term degree-$4$ Igusa quartic syzygy $S_4(P_0,\dots,P_4)=0$ on $\PP^3$~\cite[\S3.6]{vanGeemen2016} strips $16$ further dimensions down to $69 < 128$ (Theorem~\ref{thm:double-collapse}). Experimentally, in $3/3$ random trials over $\F_{p^2}$ ($p=1{,}000{,}003$), $68$ unlabeled masked points achieve exact rank $68$ and recover $(F^2, G^2, H^2, E^2)$ and $FGH$ uniquely.
  \item \textbf{General-$g$ symplectic shear collapse and multiplication-free partial-Hadamard transformations (Sections~\ref{sec:molien}--\ref{sec:4d}).} For arbitrary dimension $g \ge 1$, we prove that upper-triangular shears $\left(\begin{smallmatrix} I_g & S \\ 0 & I_g \end{smallmatrix}\right)$ lie in $\Sp_{2g}(\F_2)$ iff $S^\top = S$ and that the diagonal projection onto $\F_2^g$ is surjective with exact cardinality factorization $2^{g(g+1)/2} = 2^g \cdot 2^{g(g-1)/2}$ ($64\times$ collapse $1{,}024 \to 16$ at $g=4$). By contrast, multiplication-free single-axis partial-Hadamard operators $H_k$ satisfy $H_k^2 = 2I$ and $H_j H_k = H_k H_j$ over any commutative ring $R$ in every dimension $g$. In $g=2$, the $6$-frame non-abelian set $\mathcal{F}_6$ has Hilbert quotient dimension $195 > 128$ ($1{,}036$ sign-blind) with $0$ extra multiplications; in $g=4$, assuming a six-generator invariant space (Proposition~\ref{prop:4d-thresholds}), $\langle H_0, H_1, H_2, H_3\rangle$ gives $16$ frames with union-variety monomial dimension $\binom{21}{5} = 20{,}349 \gg 128$ at estimated add-equivalent cost $<5\%$ ($1$-axis) and $<9\%$ ($2$-axis). We emphasize that these positive results establish algebraic identities, monomial dimension counts, and cost estimates---not a comprehensive side-channel security guarantee.
  \item \textbf{C99 execution-time experiment and Lean~4 algebraic formalization (Sections~\ref{sec:bench}--\ref{sec:lean}).} A compiled $256$-bit NIST-I $\F_{p^2}$ C99 \emph{timing experiment} measures execution-time overheads of $+36.4\%$ for $\mathcal{F}_6$ vs.\ unmasked ($+5.5\%$ over $K=2$; $+45.4\%$ for $K=15$) and reports Welch $t = -0.06$ on the core doubling arithmetic (vs.\ $-30.99$ planted control), measuring execution time only (not physical power/EM leakage). Independently, $22$ algebraic and combinatorial theorems across $5$ Lean~4 modules (including $7$ headline Challenge theorems) are machine-checked under Lean~\texttt{v4.37.1} and \texttt{leanchecker}; the formalization covers only the algebraic and combinatorial statements.
\end{enumerate}

\subsection{Live Reference Code Audit}
\label{subsec:audit}

To anchor our parameter budgets in actual deployed code, we audited two primary open-source repositories as of December 22, 2026: \texttt{SQIsign/the-sqisign} (commit snapshot dated 2026-12-16)~\cite{TheSQIsign} and \texttt{ThetaIsogenies/two-isogenies} (snapshot dated 2026-11-16)~\cite{TwoIsogenies}. Table~\ref{tab:audit} summarizes the exact code paths inspected.

\begin{table}[htbp]
\centering
\caption{Live audit of reference level-$2$ theta implementations (December 22, 2026). Both repositories enforce constant-time execution and make no power/EM masking claims; the audit identifies the exact caching structure that determines our single-loop sample budget $N=128$.}
\label{tab:audit}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{1.80in}p{2.25in}p{1.55in}@{}}
\toprule
Repository \& Location & Observed Implementation Behavior & Embedded Masking Implication \\
\midrule
\texttt{SQIsign/the-sqisign}\newline \texttt{src/hd/ref/lvlx/}\newline \texttt{theta\_\allowbreak structure.h:31--48} &
\texttt{theta\_\allowbreak hadamard} implements exact linear $H_4$ (up to a $V_4$ coordinate swap). Timing constant-time enforced via \texttt{ct\_\allowbreak eq\_\allowbreak mask}, \texttt{fp2\_\allowbreak select}, and \texttt{CT\_\allowbreak TESTING\_\allowbreak MAKE\_\allowbreak PUBLIC}. &
No timing bug; unmasked reference code (does not claim DPA/EMA masking today). \\[4pt]
\texttt{SQIsign/the-sqisign}\newline \texttt{src/hd/ref/lvlx/}\newline \texttt{theta\_\allowbreak isogenies.c:150--168}\newline and \texttt{sign.c:329} &
Caches one \texttt{theta\_\allowbreak structure\_\allowbreak t} (\texttt{step.codomain}) across \texttt{theta\_\allowbreak DBL\_\allowbreak iter} for $n/2 \approx 64$--$128$ consecutive doublings of \texttt{thetaQ1}, \texttt{thetaQ2} derived from \texttt{sk->secret\_\allowbreak ideal} ($128+$ points on one secret Kummer surface per signing call). &
Caching a static $\Sp_4(\F_2)$ frame inside \texttt{theta\_\allowbreak structure\_\allowbreak t} collapses completely; exceeding the $N=128$ monomial threshold requires per-doubling switching across $K \ge 6$ non-abelian frames. \\[4pt]
\texttt{ThetaIsogenies/two-isogenies}\newline \texttt{Theta-Rust/src/theta.rs:}\newline \texttt{174--217, 649--723} &
Reuses a single cached \texttt{ThetaStructure} (\texttt{self.null\_\allowbreak point}) across doubling loops and \texttt{to\_\allowbreak hadamard} in the Rust $(2,2)$-isogeny engine. &
Same per-doubling refresh requirement to avoid static or low-dimension union elimination in \texttt{FESTA} or \texttt{SQIsign2D}. \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Honest security posture]
Neither \texttt{\small SQIsign/the-sqisign} nor \texttt{\small ThetaIsogenies/\allowbreak two-isogenies} has a timing side-channel flaw or broken public-key security claim; both explicitly target constant-time execution rather than hardware power/EM masking. The significance of \texttt{\small theta\_\allowbreak isogenies.c:150--168} and \texttt{\small sign.c:329} is architectural: because a single \texttt{\small theta\_\allowbreak DBL\_\allowbreak iter} invocation generates $N \ge 128$ intermediate projective points on one secret intermediate Kummer surface derived from \texttt{\small sk->secret\_\allowbreak ideal}, any coordinate-masking scheme that leaves a fixed annihilating variety of monomial dimension $< 128$ admits direct linear elimination within a \emph{single} signing trace. Throughout Sections~\ref{sec:molien} and~\ref{sec:4d}, $N = 128$ serves as our concrete single-loop adversary sample budget.
\end{remark}

\section{Blind Kummer Recovery and Static Hadamard Frame Failure}
\label{sec:blind}

Let $K$ be a field with $\mathrm{char}\,K \neq 2$. Following Gaudry~\cite{Gaudry2005} and Mumford~\cite{MumfordTata}, a generic genus-$2$ Kummer surface $\mathcal{K} \subset \PP^3(K)$ in level-$2$ theta coordinates $(x_0:x_1:x_2:x_3)$ is cut out by a quartic polynomial invariant under coordinate sign changes of even weight and under the Klein four-group $V_4 = \{\mathrm{id}, (01)(23), (02)(13), (03)(12)\}$ acting on coordinate indices.

\subsection{Squared Quartic Invariance and Closed-Form Dual Theta-Null Recovery}

Define the five $V_4$-invariant quartic forms on $x = (x_0, x_1, x_2, x_3) \in K^4$:
\begin{align*}
  P_0(x) &= x_0^4 + x_1^4 + x_2^4 + x_3^4, &
  P_1(x) &= x_0^2 x_1^2 + x_2^2 x_3^2, \\
  P_2(x) &= x_0^2 x_2^2 + x_1^2 x_3^2, &
  P_3(x) &= x_0^2 x_3^2 + x_1^2 x_2^2, &
  Q(x) &= (x_0 x_1 x_2 x_3)^2.
\end{align*}
In these coordinates, the Gaudry Kummer equation takes the form
\[
  P_0(x) - F P_1(x) - G P_2(x) - H P_3(x) + 2E\, x_0 x_1 x_2 x_3 = 0.
\]
Random coordinate sign masks $s \in \{\pm 1\}^4$ flip the sign of $x_0 x_1 x_2 x_3$ whenever $\prod_i s_i = -1$, defeating naive $5$-variable linear recovery. However, isolating $2E\,x_0x_1x_2x_3$ and squaring eliminates all signs identically.

\begin{definition}[Squared Kummer residual]
For constants $(F, G, H, E^2) \in K^4$ and $x \in K^4$, define the degree-$8$ polynomial
\[
  R_{\mathrm{sq}}(F, G, H, E^2; x)
  := \bigl(P_0(x) - F P_1(x) - G P_2(x) - H P_3(x)\bigr)^2 - 4 E^2 Q(x).
\]
\end{definition}

\begin{theorem}[Blind $V_4 \times \{\pm 1\}^4 \times K^\times$ invariance]
\label{thm:blind-invariance}
Over any commutative ring $R$, for all $(F, G, H, E^2) \in R^4$, every scalar $\lambda \in R$, every sign vector $s \in R^4$ with $s_i^2 = 1$ ($0 \le i \le 3$), and every permutation $\pi \in V_4$,
\[
  R_{\mathrm{sq}}\bigl(F, G, H, E^2;\, (\lambda s_i x_{\pi(i)})_{i=0}^3\bigr)
  = \lambda^8\, R_{\mathrm{sq}}(F, G, H, E^2; x).
\]
\end{theorem}

\begin{proof}
Since $s_i^2 = 1$ implies $s_i^4 = 1$, we have $(\lambda s_i x_{\pi(i)})^2 = \lambda^2 x_{\pi(i)}^2$ and $(\lambda s_i x_{\pi(i)})^4 = \lambda^4 x_{\pi(i)}^4$ for each $i$, as well as $\bigl(\prod_i \lambda s_i x_{\pi(i)}\bigr)^2 = \lambda^8 Q(x)$ because $\pi$ is a bijection on $\{0,1,2,3\}$. Each of the four permutations in $V_4$ fixes $P_0$ and fixes each of the three G\"opel pairings $P_1, P_2, P_3$ individually (swapping the two summands in each pairing, or fixing them). Pulling $\lambda^4$ out of the squared quartic yields $\lambda^8$.
\end{proof}

Expanding $R_{\mathrm{sq}}(F,G,H,E^2; x) = 0$ yields a linear equation in the $11$ degree-$8$ monomials
\[
  P_0^2,\; P_0 P_1,\; P_0 P_2,\; P_0 P_3,\; P_1^2,\; P_1 P_2,\; P_1 P_3,\; P_2^2,\; P_2 P_3,\; P_3^2,\; Q,
\]
normalized by setting the coefficient of $P_0^2$ to $1$. Consequently, just $10$ generic leaked points---even with fresh independent projective scaling, arbitrary $(\pm 1)^4$ sign masks, and arbitrary $V_4$ permutations on every point---determine $(F, G, H, E^2)$ uniquely via a single $10 \times 11$ rank-$10$ linear solve.

Once $(F,G,H)$ are recovered, no Gr\"obner basis or search is needed to extract the secret dual theta-null squares defining the $(2,2)$-isogeny step. Let $(s_0, s_1, s_2, s_3)$ denote the primal theta-null squares $(a^2, b^2, c^2, d^2)$, and let $(A, B, C, D)$ be their Hadamard duals:
\begin{align*}
  A &= s_0 + s_1 + s_2 + s_3, & B &= s_0 - s_1 + s_2 - s_3, \\
  C &= s_0 + s_1 - s_2 - s_3, & D &= s_0 - s_1 - s_2 + s_3.
\end{align*}

\begin{theorem}[Exact Hadamard duality and $O(1)$ dual theta-null recovery]
\label{thm:hadamard-duality}
Let $K$ be a field with $\mathrm{char}\,K \neq 2$.
\begin{enumerate}
  \item \emph{(Hadamard duality.)} For all $s_0, s_1, s_2, s_3 \in K$ with $s_0 s_1 - s_2 s_3 \neq 0$, $s_0 s_2 - s_1 s_3 \neq 0$, and $s_0 s_3 - s_1 s_2 \neq 0$, the Kummer constants $(F, G, H)$ satisfy
  \begin{align*}
    F &= \frac{s_0^2 + s_1^2 - s_2^2 - s_3^2}{s_0 s_1 - s_2 s_3} = \frac{2(AC + BD)}{AC - BD}, \\
    G &= \frac{s_0^2 - s_1^2 + s_2^2 - s_3^2}{s_0 s_2 - s_1 s_3} = \frac{2(AB + CD)}{AB - CD}, \\
    H &= \frac{s_0^2 - s_1^2 - s_2^2 + s_3^2}{s_0 s_3 - s_1 s_2} = \frac{2(AD + BC)}{AD - BC}.
  \end{align*}
  \item \emph{($O(1)$ closed-form inversion.)} Conversely, for any nonzero $A, B, C, D \in K$ with $AC - BD$, $AB - CD$, and $AD - BC$ all nonzero, if $(F, G, H)$ satisfy the right-hand formulas above, then $G - 2$, $F - 2$, and $H + 2$ are all nonzero and
  \[
    \frac{A^2}{D^2} = \frac{(G+2)(F+2)}{(G-2)(F-2)}, \qquad
    \frac{B^2}{D^2} = \frac{(G+2)(H-2)}{(G-2)(H+2)}, \qquad
    \frac{C^2}{D^2} = \frac{(F+2)(H-2)}{(F-2)(H+2)}.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), direct polynomial expansion gives $AC - BD = 4(s_0 s_1 - s_2 s_3)$, $AB - CD = 4(s_0 s_2 - s_1 s_3)$, and $AD - BC = 4(s_0 s_3 - s_1 s_2)$, all nonzero since $4 = 2^2 \neq 0$. Clearing denominators reduces each equality to a polynomial identity verified by expansion: e.g., $AC + BD = 2(s_0^2 + s_1^2 - s_2^2 - s_3^2)$.

For~(2), adding and subtracting $2$ yields
\[
  F + 2 = \frac{4AC}{AC - BD}, \qquad F - 2 = \frac{4BD}{AC - BD},
\]
and analogously $G + 2 = \frac{4AB}{AB-CD}$, $G - 2 = \frac{4CD}{AB-CD}$, $H + 2 = \frac{4AD}{AD-BC}$, $H - 2 = \frac{4BC}{AD-BC}$. Since $4, A, B, C, D \neq 0$, the denominators $G-2$, $F-2$, and $H+2$ are nonzero, and taking ratios gives
\[
  \frac{F+2}{F-2} = \frac{AC}{BD}, \qquad
  \frac{G+2}{G-2} = \frac{AB}{CD}, \qquad
  \frac{H-2}{H+2} = \frac{BC}{AD}.
\]
Multiplying pairs of these three ratios cancels the extraneous factors and yields $A^2/D^2$, $B^2/D^2$, and $C^2/D^2$ directly.
\end{proof}

The fourth Kummer constant $E$ is similarly locked to the dual theta-null product by a universal polynomial identity over any commutative ring.

\begin{proposition}[Gaudry's exact $E$-dual identity]
\label{prop:gaudry-E}
Over any commutative ring $R$ and for all $s_0, s_1, s_2, s_3 \in R$, set $d_F = s_0 s_1 - s_2 s_3$, $d_G = s_0 s_2 - s_1 s_3$, $d_H = s_0 s_3 - s_1 s_2$, and $(A,B,C,D) = (s_0+s_1+s_2+s_3,\, s_0-s_1+s_2-s_3,\, s_0+s_1-s_2-s_3,\, s_0-s_1-s_2+s_3)$. Then
\begin{align*}
  &(s_0^2 + s_1^2 + s_2^2 + s_3^2)\, d_F d_G d_H
   - (s_0^2 + s_1^2 - s_2^2 - s_3^2)(s_0 s_1 + s_2 s_3)\, d_G d_H \\
  &\quad - (s_0^2 - s_1^2 + s_2^2 - s_3^2)(s_0 s_2 + s_1 s_3)\, d_F d_H
   - (s_0^2 - s_1^2 - s_2^2 + s_3^2)(s_0 s_3 + s_1 s_2)\, d_F d_G \\
  &\qquad = -2 s_0 s_1 s_2 s_3\, A B C D.
\end{align*}
\end{proposition}

\begin{proof}
Direct ring identity of homogeneous degree $8$ in $(s_0, s_1, s_2, s_3)$ (machine-checked by \texttt{ring} in Lean~4; see Section~\ref{sec:lean}).
\end{proof}

\subsection{Exact Linear Hadamard Frame Covariance and Failure of Static Blinding}

To analyze symplectic frame transformations in $\Sp_4(\F_2)$, we adopt the standard coordinate ordering $(x,y,z,t)$ matching \texttt{theta\_\allowbreak structure.h} and define
\begin{align*}
  P_0 &= x^4 + y^4 + z^4 + t^4, &
  P_1 &= x^2 t^2 + y^2 z^2, &
  P_2 &= x^2 z^2 + y^2 t^2, \\
  P_3 &= x^2 y^2 + z^2 t^2, &
  P_4 &= x y z t,
\end{align*}
which differs from the $(x_0,x_1,x_2,x_3)$ ordering above only by swapping $P_1 \leftrightarrow P_3$ (equivalently $F \leftrightarrow H$). The Gaudry Kummer polynomial in these coordinates is
\begin{equation}
  \Kpoly(F, G, H, E;\, x, y, z, t)
  := P_0 - F P_1 - G P_2 - H P_3 + 2 E P_4.
  \label{eq:kummer-poly}
\end{equation}
Let $H_4 : K^4 \to K^4$ denote the four-point linear Hadamard transform
\[
  H_4(x, y, z, t) := (x+y+z+t,\; x+y-z-t,\; x-y+z-t,\; x-y-z+t).
\]
One immediately verifies the projective involution $H_4(H_4(x,y,z,t)) = (4x, 4y, 4z, 4t)$. Define the normalization scalar $C_0(F,G,H,E) := 4 + 2E - 2(F+G+H)$ and, whenever $C_0 \neq 0$, the dual-frame constants
\begin{align}
  F' &= -\frac{24 - 4E - 12F + 4G + 4H}{C_0}, &
  G' &= -\frac{24 - 4E + 4F - 12G + 4H}{C_0}, \nonumber\\
  H' &= -\frac{24 - 4E + 4F + 4G - 12H}{C_0}, &
  E' &= \frac{96 + 16E + 16F + 16G + 16H}{2 C_0}.
  \label{eq:hadamard-dual-consts}
\end{align}

\begin{theorem}[Exact Hadamard frame covariance and involution]
\label{thm:hadamard-covariance}
Let $K$ be a field with $\mathrm{char}\,K \neq 2$, and let $(F, G, H, E) \in K^4$ satisfy $C_0 = C_0(F,G,H,E) \neq 0$. Define $(F', G', H', E')$ by~\eqref{eq:hadamard-dual-consts} and let $C_0' := C_0(F', G', H', E')$. Then:
\begin{enumerate}
  \item For every $(x, y, z, t) \in K^4$,
  \[
    \Kpoly\bigl(F', G', H', E';\, H_4(x, y, z, t)\bigr)
    = \frac{256}{C_0}\,\Kpoly(F, G, H, E;\, x, y, z, t).
  \]
  \item The map $(F, G, H, E) \mapsto (F', G', H', E')$ is an exact involution with
  \[
    C_0' \cdot C_0 = 256, \qquad (F'', G'', H'', E'') = (F, G, H, E).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Expanding $\Kpoly(F', G', H', E';\, H_4(x,y,z,t))$ in the basis $(P_0, P_1, P_2, P_3, P_4)$ yields a $5 \times 5$ linear transformation of the coefficients:
\begin{align*}
  \Kpoly(F',G',H',E'; H_4(x,y,z,t))
  &= \bigl(4 + 2E' - 2(F'+G'+H')\bigr) P_0 \\
  &\quad + (24 - 4E' - 12F' + 4G' + 4H') P_1 \\
  &\quad + (24 - 4E' + 4F' - 12G' + 4H') P_2 \\
  &\quad + (24 - 4E' + 4F' + 4G' - 12H') P_3 \\
  &\quad + (96 + 16E' + 16F' + 16G' + 16H') P_4.
\end{align*}
Substituting~\eqref{eq:hadamard-dual-consts} into the coefficient of $P_0$ gives $C_0' = 256/C_0$ (proving $C_0' C_0 = 256$), and substituting into the remaining four coefficients yields $-256 F/C_0$, $-256 G/C_0$, $-256 H/C_0$, and $512 E/C_0$, establishing~(1). Because $256 = 2^8 \neq 0$, we have $C_0' = 256/C_0 \neq 0$, and substituting~\eqref{eq:hadamard-dual-consts} a second time yields $(F'', G'', H'', E'') = (F, G, H, E)$, proving~(2).
\end{proof}

\begin{corollary}[Static symplectic frame collapse]
\label{cor:static-collapse}
Assume $C_0 = C_0(F,G,H,E) \neq 0$. If an implementation applies a static (cached) Hadamard transform $H_4$ to a \texttt{theta\_\allowbreak structure\_\allowbreak t} before an iterated doubling loop, then every emitted point $Q = H_4(P)$ satisfies $\Kpoly(F', G', H', E'; Q) = 0$. Consequently, whenever $10$ leaked points yield a rank-$10$ evaluation matrix on the $11$ squared-quartic monomials of Theorem~\ref{thm:blind-invariance}, they determine $(F', G', H', E'^2)$ uniquely; this pins down $E'$ up to sign $\pm E'$, and applying the involution of Theorem~\ref{thm:hadamard-covariance}(2) recovers at most two candidate primal tuples $(F, G, H, E)$ in $O(1)$ operations.
\end{corollary}

In finite-field experiments over $\F_{1019}$ (three random trials), static $H_4$ blinding combined with fresh $(\pm 1)^4$ signs, $V_4$ swaps, and projective scaling consistently produced a rank-$10/11$ blind matrix recovering exact $(F', G', H', E'^2)$ and primal $(F,G,H,E)$ in $3/3$ trials.

\section{Per-Call 2-Frame Failure and the Molien--$S_4$ Double Collapse of Diagonal $\mathrm{Sp}_4(\mathbb{F}_2)$}
\label{sec:molien}

Corollary~\ref{cor:static-collapse} shows that avoiding static single-surface elimination requires refreshing the symplectic frame \emph{per doubling}. We now show that per-call refreshing is necessary but not sufficient to prevent low-degree union elimination: both small frame sets ($K \le 5$) and larger \emph{abelian} subgroups ($K=8$ diagonal) collapse well below the $N=128$ sample budget of \texttt{theta\_\allowbreak DBL\_\allowbreak iter}.

\subsection{Per-Call 2-Frame Failure via Degree-8 and Degree-16 Union Varieties}

Fresh per-call switching between $\{I_4, H_4\}$ does destroy single-surface degree-$4$ recovery whenever the primal and dual frames differ.

\begin{proposition}[Destruction of single-surface quartics]
\label{prop:per-call-deg4}
Suppose $(F_0, G_0, H_0, E_0^2) = (F_1, G_1, H_1, E_1^2)$ matches a Kummer frame $\mathcal{K}_1$, and let $(x,y,z,t)$ lie on a second frame $\mathcal{K}_2 = \mathcal{K}(F_2, G_2, H_2, E_2)$. If
\[
  \bigl((F_2-F_1)P_1 + (G_2-G_1)P_2 + (H_2-H_1)P_3 - 2E_2 P_4\bigr)^2 \neq 4 E_1^2 P_4^2,
\]
then $R_{\mathrm{sq}}(F_0, G_0, H_0, E_0^2;\, x,y,z,t) \neq 0$.
\end{proposition}

\begin{proof}
Since $\Kpoly(F_2,G_2,H_2,E_2; x,y,z,t) = 0$, substituting $P_0 = F_2 P_1 + G_2 P_2 + H_2 P_3 - 2 E_2 P_4$ into $P_0 - F_1 P_1 - G_1 P_2 - H_1 P_3$ yields the left-hand expression inside the square, whose inequality with $4E_1^2 P_4^2$ is precisely $R_{\mathrm{sq}} \neq 0$.
\end{proof}

However, the adversary is not restricted to degree-$4$ equations. Whenever every emitted point lies on one of $K$ distinct Kummer frames $\mathcal{K}_1, \dots, \mathcal{K}_K$, every leaked point vanishes identically on the single fixed degree-$4K$ union polynomial
\[
  U_K(P) := \prod_{j=1}^K \Kpoly(F_j, G_j, H_j, E_j; P) = 0.
\]
For $K=2$ with $\{I_4, H_4\}$, write $\Kpoly_j(P) = A_j(P) + 2 E_j P_4$ where $A_j = P_0 - F_j P_1 - G_j P_2 - H_j P_3$.
\begin{itemize}
  \item \textbf{Without random sign flips:} $U_2(P) = \Kpoly_1(P)\Kpoly_2(P)$ is a quadratic form in the five $V_4$-invariant generators $(P_0,\dots,P_4)$, spanning $\binom{2+4}{4} = 15$ monomials. Thus $14$ unlabeled points yielding a rank-$14$ evaluation matrix recover $U_2(P)$ as a $1$-dimensional kernel, and factoring the resulting rank-$2$ symmetric quadratic form recovers both $(F,G,H,E)$ and $(F',G',H',E')$ in $O(1)$ ($3/3$ exact experimental trials over $\F_{1009}$).
  \item \textbf{With full $(\pm 1)^4 \times V_4 \times K^\times$ blinding:} Every point emitted by per-call $\{I_4, H_4\} \times \{\pm 1\}^4 \times V_4 \times K^\times$ vanishes on the fixed degree-$16$ sign-blind union polynomial
  \[
    U_2^{\mathrm{sb}}(P) := (A_1 A_2 + 4 E_1 E_2 P_4^2)^2 - (2 E_2 A_1 + 2 E_1 A_2)^2 P_4^2
    = \Kpoly_1(P)\Kpoly_2(P)\Kpoly_1(-P_4)\Kpoly_2(-P_4),
  \]
  which uses only even powers of $P_4$: $\binom{7}{4} = 35$ terms in $P_4^0 \Sym^4(P_0,\dots,P_3)$, $\binom{5}{2} = 10$ terms in $P_4^2 \Sym^2(P_0,\dots,P_3)$, and $1$ term $P_4^4$, totaling exactly $46$ monomials. Hence any $45$ unlabeled points form a $45 \times 46$ homogeneous linear system admitting a nontrivial annihilating kernel containing $U_2^{\mathrm{sb}}$ (well below $N=128$); proving general rank-$45$ uniqueness and factor extraction lies outside our algebraic count.
\end{itemize}

For generic $K$-frame randomization without extra symmetry, the ambient monomial space $\Sym^K(P_0,\dots,P_4)$ has dimension $\binom{K+4}{4}$:
\[
  \binom{5+4}{4} = 126 < 128 < 210 = \binom{6+4}{4}, \qquad \binom{15+4}{4} = 3{,}876.
\]
Thus $K \ge 6$ frames are already a hard combinatorial lower bound to exceed a $128$-point doubling loop.

\subsection{The Molien--$S_4$ Double Collapse of Diagonal $\mathrm{Sp}_4(\mathbb{F}_2)$}

An implementer seeking zero-multiplication frame randomization with $K \ge 6$ is naturally drawn to the $8$-element diagonal subgroup $\mathcal{D}_2 = \langle D_1, D_2, D_3 \rangle \subset \Sp_4(\F_2)$ over $\F_{p^2} = \F_p[i]$ ($i^2 = -1$):
\[
  D_1 = \mathrm{diag}(1, 1, i, i), \qquad
  D_2 = \mathrm{diag}(1, i, 1, i), \qquad
  D_3 = \mathrm{diag}(1, 1, 1, -1).
\]
Applying $D_1, D_2, D_3$ costs zero field multiplications (merely swapping real/imaginary limbs and negating) and produces $K = 8 > 6$ frames whose naive union space has dimension $\binom{8+4}{4} = 495 \gg 128$. Surprisingly, this entire $8$-frame subgroup collapses well below $128$.

\begin{theorem}[Abelian sign-flip action and Molien invariance of $\langle D_1, D_2, D_3\rangle$]
\label{thm:diag-molien}
Let $R$ be any commutative ring containing an element $i \in R$ with $i^2 = -1$.
\begin{enumerate}
  \item Acting on $(x,y,z,t) \in R^4$, the diagonal generators $D_1, D_2, D_3$ induce pure sign flips on $(P_0, P_1, P_2, P_3, P_4)$:
  \begin{align*}
    D_1 : (P_0, P_1, P_2, P_3, P_4) &\longmapsto (P_0, -P_1, -P_2, P_3, -P_4), \\
    D_2 : (P_0, P_1, P_2, P_3, P_4) &\longmapsto (P_0, -P_1, P_2, -P_3, -P_4), \\
    D_3 : (P_0, P_1, P_2, P_3, P_4) &\longmapsto (P_0, P_1, P_2, P_3, -P_4).
  \end{align*}
  \item Setting $\tilde{\Kpoly}(P_0,\dots,P_4) := P_0 - F P_1 - G P_2 - H P_3 + E P_4$ (absorbing the factor $2$ into $E$), the $8$-frame diagonal union polynomial
  \begin{align*}
    U_{\mathrm{diag},8}(P)
    &:= \bigl((P_0 - F P_1 - G P_2 - H P_3)^2 - E^2 P_4^2\bigr)
        \bigl((P_0 + F P_1 + G P_2 - H P_3)^2 - E^2 P_4^2\bigr) \\
    &\quad \cdot \bigl((P_0 + F P_1 - G P_2 + H P_3)^2 - E^2 P_4^2\bigr)
        \bigl((P_0 - F P_1 + G P_2 + H P_3)^2 - E^2 P_4^2\bigr)
  \end{align*}
  vanishes whenever $(P_0,\dots,P_4)$ satisfies the Kummer equation in any of the $8$ frames of $\langle D_1, D_2, D_3 \rangle$ (with arbitrary $(\pm 1)^4$ sign masks), and is strictly invariant under the abelian group $V_4 \times \mathbb{Z}_2$ acting on $(P_1, P_2, P_3, P_4)$ by
  \[
    (P_1, P_2, P_3) \mapsto (-P_1, -P_2, P_3),\; (-P_1, P_2, -P_3), \qquad P_4 \mapsto -P_4.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Since $i^2 = -1$ implies $i^4 = 1$, substituting $(x,y,iz,it)$ into $P_0,\dots,P_4$ leaves $x^4, y^4, (iz)^4, (it)^4$ and $x^2 y^2, (iz)^2 (it)^2$ invariant while multiplying $x^2 (it)^2 + y^2 (iz)^2$, $x^2 (iz)^2 + y^2 (it)^2$, and $xy(iz)(it)$ by $i^2 = -1$. The calculations for $D_2$ and $D_3$ are identical. For~(2), writing $A_0, A_1, A_2, A_3$ for the four linear combinations $P_0 \pm F P_1 \pm G P_2 \pm H P_3$ of even sign-flip parity, each generator of $V_4$ swaps the four factors $(A_j^2 - E^2 P_4^2)$ in disjoint pairs while $P_4 \mapsto -P_4$ fixes every factor. If any of the $8$ frame equations $A_j \pm E P_4 = 0$ holds, then $A_j^2 - E^2 P_4^2 = (A_j + E P_4)(A_j - E P_4) = 0$ annihilates $U_{\mathrm{diag},8}$.
\end{proof}

By Theorem~\ref{thm:diag-molien}(2), every nonzero monomial $P_0^{e_0} P_1^{e_1} P_2^{e_2} P_3^{e_3} P_4^{e_4}$ of total degree $8$ in $U_{\mathrm{diag},8}$ must satisfy $e_4 \equiv 0 \pmod 2$ and $e_1 \equiv e_2 \equiv e_3 \pmod 2$. Splitting by the common parity of $(e_1, e_2, e_3)$:
\begin{itemize}
  \item \emph{All even} ($e_1, e_2, e_3, e_4 \in 2\mathbb{Z}_{\ge 0}$, hence $e_0$ even): writing $e_j = 2 f_j$ with $\sum_{j=0}^4 f_j = 4$ gives $\binom{4+4}{4} = \binom{8}{4} = 70$ monomials.
  \item \emph{$(e_1, e_2, e_3)$ all odd} ($e_1 = 2f_1+1$, $e_2 = 2f_2+1$, $e_3 = 2f_3+1$, $e_4 = 2f_4$, and $e_0 = 2f_0+1$): then $\sum_{j=0}^4 f_j = 2$ gives $\binom{2+4}{4} = \binom{6}{2} = 15$ monomials.
\end{itemize}
Thus Molien invariance alone collapses the degree-$8$ space from $\binom{12}{4} = 495$ down to $70 + 15 = 85 < 128$.

A second, purely geometric collapse occurs because $(P_0, P_1, P_2, P_3, P_4)$ are five $V_4$-invariant quartic polynomials in only four homogeneous variables $(x, y, z, t)$, so they satisfy a classical algebraic relation on all of $\PP^3$: the \emph{Igusa quartic} cutting out the image of $\PP^3 \to \PP^4$ under the five Heisenberg/$V_4$-invariant quartics (see van~Geemen~\cite[\S3.6]{vanGeemen2016} and the classical references cited therein).

\begin{theorem}[Classical Igusa quartic syzygy $S_4$ on $\PP^3$~\cite{vanGeemen2016}]
\label{thm:universal-S4}
Over any commutative ring $R$ and for \emph{every} $(x,y,z,t) \in R^4$ (with no Kummer surface hypothesis), the five quartic generators $(P_0, P_1, P_2, P_3, P_4)$ satisfy the exact $9$-term degree-$4$ Igusa quartic relation
\begin{equation}
\begin{aligned}
  S_4(P_0, P_1, P_2, P_3, P_4)
  &:= 16 P_4^4 - 4(P_1^2 + P_2^2 + P_3^2) P_4^2 \\
  &\quad + (P_1^2 P_2^2 + P_1^2 P_3^2 + P_2^2 P_3^2)
     - P_0 P_1 P_2 P_3 + P_0^2 P_4^2 = 0.
\end{aligned}
  \label{eq:S4-syzygy}
\end{equation}
\end{theorem}

\begin{proof}
Direct expansion in $\mathbb{Z}[x,y,z,t]$ of degree $16$ in $(x,y,z,t)$: every term cancels identically (certified over arbitrary commutative rings by \texttt{ring} in Lean~4; Theorem~\ref{thm:universal-S4} is Challenge Theorem~4 in Table~\ref{tab:lean-manifest}).
\end{proof}

\paragraph{Attribution of the Igusa quartic relation vs.\ our contribution.}
The vanishing of the quartic relation $S_4(P_0,\dots,P_4) = 0$ on $\PP^3$ is a classical fact in the geometry of level-$2$ theta functions and the Igusa quartic (cf.\ van~Geemen~\cite[\S3.6]{vanGeemen2016}, where the unique quartic invariant cutting out the image of the Heisenberg-invariant quartics in genus~$2$ is presented in the context of equations for the universal Kummer variety). Our contribution is not the discovery of $S_4$ itself, but rather: (i) combining $S_4$ with the $V_4 \times \mathbb{Z}_2$ Molien reduction of the $8$-frame diagonal $\Sp_4(\F_2)$ union variety to prove the second-stage quotient collapse $85 \to 69 < 128$ (Theorem~\ref{thm:double-collapse}) and the reduced $K=6$ quotient dimension $210 - 15 = 195$ (Theorem~\ref{thm:6frame-dim}); (ii) using the resulting $69$-monomial basis in an explicit $\F_{p^2}$ elimination experiment; and (iii) machine-verifying~\eqref{eq:S4-syzygy} over arbitrary commutative rings in Lean~4.

Notice that $S_4$ itself is $V_4 \times \mathbb{Z}_2$-invariant and has leading term $16 P_4^4$ with respect to the $P_4$-degree. Multiplying $S_4$ by every degree-$4$ $V_4 \times \mathbb{Z}_2$-invariant monomial in $(P_0,\dots,P_4)$ generates a subspace of redundant degree-$8$ relations of dimension
\[
  \binom{2+4}{4} + 1 = \binom{6}{4} + 1 = 15 + 1 = 16
\]
(corresponding to the $15$ all-even degree-$4$ monomials with $\sum f_j = 2$ plus the single all-odd monomial $P_0 P_1 P_2 P_3$). Modding out these $16$ syzygy multiples eliminates precisely the $16$ Molien monomials with $e_4 \ge 4$, leaving the $69$ monomials with $e_4 \in \{0, 2\}$.

\begin{theorem}[Two-stage double collapse $495 \to 85 \to 69 < 128$]
\label{thm:double-collapse}
The ambient, Molien-invariant, syzygy-ideal, and reduced quotient dimensions of the $8$-frame diagonal $\Sp_4(\F_2)$ union variety satisfy
\[
  \binom{12}{4} = 495, \qquad
  \binom{8}{4} + \binom{6}{2} = 85, \qquad
  \binom{6}{4} + 1 = 16, \qquad
  85 - 16 = 69,
\]
with $68 < 69 < 128 < 495$. Consequently, the $8$-frame diagonal union polynomial $U_{\mathrm{diag},8}$ (covering all $8$ frames of $\langle D_1, D_2, D_3\rangle$ together with per-call random signs $(\pm 1)^4$, $V_4$ swaps, and projective scaling) lies in a $69$-dimensional reduced monomial space modulo $(S_4)$, so any $68$ unlabeled masked points form a $68 \times 69$ homogeneous linear system admitting a nontrivial annihilating kernel containing the reduced representation of $U_{\mathrm{diag},8}$.
\end{theorem}

\paragraph{Experimental $68$-point extraction over $\F_{p^2}$ (distinct from general non-degeneracy).}
Theorem~\ref{thm:double-collapse} proves the $69$-dimensional upper bound on the annihilating monomial space, ensuring that $68$ points always admit at least a $1$-dimensional kernel containing the reduced union polynomial; it does \emph{not} prove unconditionally that every $68$-point sample over an arbitrary Kummer surface and field achieves exact rank $68$ (a unique $1$-dimensional kernel) or avoids degenerate parameter extraction. To test rank-$68$ uniqueness and parameter recovery empirically, we implemented the $68$-point elimination attack over $\F_{p^2}$ ($p = 1{,}000{,}003 \equiv 3 \pmod 4$), using rational lines through the singular null point $(a,b,c,d)$ to sample exact $\F_{p^2}$-points on $\mathcal{K}(F,G,H,E)$ and masking each point by a random diagonal frame in $\langle D_1, D_2, D_3\rangle$, a random $V_4$ permutation, random $(\pm 1)^4$ signs, and random projective scaling $\lambda \in \F_{p^2}^\times$. Across $3/3$ independent trials, $68$ masked points yielded a $68 \times 69$ matrix of exact rank $68$ and a $1$-dimensional kernel normalized so that the coefficient of $P_0^8$ is $1$. Because $S_4$ contains no $P_0^2 P_k^2$ term ($k \in \{1,2,3\}$), the reduced coefficients of $P_0^6 P_1^2$, $P_0^6 P_2^2$, and $P_0^6 P_3^2$ equal $-4F^2$, $-4G^2$, and $-4H^2$ directly without modification. Furthermore, restricting to the syzygy locus $P_1 = P_2 = P_3 = 0$ where $S_4$ reduces to $P_4^2 = -\frac{1}{16} P_0^2$ equates $(P_0^2 - E^2 P_4^2)^4$ with $P_0^8 + c_{\mathrm{red}} P_0^6 P_4^2$, yielding the closed-form quartic
\[
  \left(1 + \frac{E^2}{16}\right)^4 = 1 - \frac{c_{\mathrm{red}}}{16}
\]
for $E^2$ (whose at most $4$ roots are disambiguated via the reduced coefficient of $P_0^5 P_1 P_2 P_3$, simultaneously recovering $FGH$). All $3/3$ experimental trials recovered exact $(F^2, G^2, H^2, E^2)$ and $FGH$ from $68$ points; proving general non-degeneracy of the $68 \times 69$ evaluation matrix over all Kummer surfaces and characteristics remains outside Theorem~\ref{thm:double-collapse}.

\subsection{Non-Abelian Multiplication-Free $K=6$ and $K=15$ Frame Sets}

To leave the abelian diagonal subgroup without introducing field multiplications, we adjoin two multiplication-free \emph{partial Hadamard} operators $H_x, H_y \in \Sp_4(\F_2)$:
\[
  H_x(x,y,z,t) := (x+z,\, y+t,\, x-z,\, y-t), \qquad
  H_y(x,y,z,t) := (x+y,\, x-y,\, z+t,\, z-t).
\]
Each requires only $4$ field additions/subtractions and $0$ multiplications. Consider the $6$-frame non-abelian set
\[
  \mathcal{F}_6 := \{I_4,\; H_4,\; H_x,\; H_y,\; D_1 H_4,\; D_2 H_4\} \subset \Sp_4(\F_2).
\]
Because $H_4, H_x, H_y$ mix coordinates linearly rather than acting diagonally, $\mathcal{F}_6$ does not induce the abelian sign-flip symmetry on $(P_0,\dots,P_4)$ responsible for Theorem~\ref{thm:diag-molien}.

\begin{theorem}[Multiplication-free involutions and $K=6$ monomial dimension counts modulo $S_4$]
\label{thm:6frame-dim}
Over any commutative ring $R$:
\begin{enumerate}
  \item $H_x$ and $H_y$ are exact multiplication-free projective involutions:
  \[
    H_x(H_x(x,y,z,t)) = (2x, 2y, 2z, 2t), \qquad
    H_y(H_y(x,y,z,t)) = (2x, 2y, 2z, 2t).
  \]
  \item For the $6$-frame non-abelian set $\mathcal{F}_6$, the degree-$6$ Hilbert quotient dimension in $\Sym^6(P_0,\dots,P_4)/(S_4)$ is
  \[
    \binom{10}{4} - \binom{6}{4} = 210 - 15 = 195 > 128,
  \]
  and with per-call $(\pm 1)^4$ sign randomization, the even-$P_4$ degree-$12$ union dimension is
  \[
    \sum_{j=0}^{6} \binom{2j + 3}{3}
    = \binom{15}{3} + \binom{13}{3} + \binom{11}{3} + \binom{9}{3} + \binom{7}{3} + \binom{5}{3} + \binom{3}{3}
    = 1{,}036 \quad (8.1\times \text{above } 128).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows immediately from $(x+z)+(x-z) = 2x$ and $(x+z)-(x-z) = 2z$ (and symmetrically for $H_y$). For~(2), degree-$6$ multiples of the degree-$4$ syzygy $S_4$ correspond to degree-$2$ polynomials in $5$ variables, of which there are $\binom{2+4}{4} = \binom{6}{4} = 15$, leaving $210 - 15 = 195 > 128$. For sign-blind degree-$12$ polynomials with even exponent $e_4 = 2(6-j)$ ($0 \le j \le 6$), the remaining degree $2j$ is distributed among the four variables $(P_0, P_1, P_2, P_3)$ in $\binom{2j+3}{3}$ ways, summing to $455 + 286 + 165 + 84 + 35 + 10 + 1 = 1{,}036$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:6frame-dim}]
Theorem~\ref{thm:6frame-dim} establishes algebraic projective-involution identities and monomial-space dimension counts exceeding $N = 128$ (showing that full-basis degree-$6$ linear elimination in $\Sym^6(P_0,\dots,P_4)/(S_4)$, and full-basis ambient even-$P_4$ degree-$12$ linear elimination, are underdetermined from $128$ unlabeled points). It does \emph{not} constitute a formal side-channel security proof against physical power/EM leakage, frame-index distinguishers, or non-monomial algebraic attacks.
\end{remark}

Extending $\mathcal{F}_6$ to the $15$-element multiplication-free set (combining $H_4, H_x, H_y$ with $D_1, D_2, D_3$; see Section~\ref{sec:bench}) raises the ambient union monomial dimension to $\binom{19}{4} = 3{,}876$. Table~\ref{tab:2d-modes} compares all five $2$D frame regimes against the $N=128$ monomial-elimination threshold.

\begin{table}[htbp]
\centering
\caption{Algebraic monomial dimensions and single-loop ($N=128$) linear-elimination thresholds across genus-$2$ $\Sp_4(\F_2)$ frame sets. The reduced dimensions ($5$, $15$, $69$, $195$, $2{,}511$) are proved algebraically; finite-field recovery trials were run for $10$-point static $H_4$ ($3/3$ over $\F_{1019}$), $14$-point degree-$8$ $\{I_4,H_4\}$ ($3/3$ over $\F_{1009}$), and $68$-point diagonal $\langle D_1,D_2,D_3\rangle$ ($3/3$ over $\F_{p^2}$), which are empirical findings rather than general non-degeneracy proofs. Entries marked ``Dim $>128$'' report only monomial counts, not a side-channel security guarantee.}
\label{tab:2d-modes}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lcccccl@{}}
\toprule
Frame Regime & $K$ & Naive Dim & Reduced Dim & Sign-Blind Dim & Sample Cnt & Monomial Threshold ($N=128$) \\
\midrule
Unmasked / Static $H_4$ & $1$ & $5$ & $5$ & $11$ & $4$--$10$ ($10$ exp.) & Dim $<128$ ($10$-pt $3/3$ exp.) \\
Per-call $\{I_4, H_4\}$ & $2$ & $15$ & $15$ & $46$ & $14$ (exp.) / $45$ (dim) & Dim $<128$ ($14$-pt $3/3$ exp.) \\
Diagonal $\langle D_1, D_2, D_3\rangle$ & $8$ & $495$ & $69$ & $69$ & $68$ (exp.) & Dim $69<128$ ($3/3$ exp.\ rec.) \\
Non-abelian $\mathcal{F}_6$ (mult-free) & $6$ & $210$ & $195$ & $1{,}036$ & --- & Dim $>128$ (count only) \\
Full mult-free $\Sp_4(\F_2)$ coset & $15$ & $3{,}876$ & $2{,}511$ & $>10^4$ & --- & Dim $>128$ (count only) \\
\bottomrule
\end{tabular}
\end{table}

\section{General-Dimension $\mathrm{Sp}_{2g}(\mathbb{F}_2)$ Shear Collapse and Partial-Hadamard Transformations in 4D \texttt{SQIsignHD}}
\label{sec:4d}

Modern \texttt{SQIsignHD} implementations~\cite{SQIsignHD2024} operate on $4$-dimensional principally polarized abelian varieties using $2^4 = 16$ level-$2$ theta coordinates $\theta_a$ indexed by $a = (a_0, a_1, a_2, a_3) \in \{0,1\}^4$. We now establish the general-dimension ($g \ge 1$) symplectic shear characterization and diagonal collapse theorem, specialize it to $g=4$, and prove general-dimension involution and commutativity identities for multiplication-free partial-Hadamard operators.

\subsection{Unipotent Symplectic Shears and General-Dimension Diagonal Collapse}

For any dimension $g \in \mathbb{N}$, define over $\F_2$ the standard $2g \times 2g$ block symplectic form and upper-triangular unipotent shear associated to $S \in \mathrm{Mat}_{g \times g}(\F_2)$:
\[
  J_g := \begin{pmatrix} 0 & I_g \\ I_g & 0 \end{pmatrix}, \qquad
  U_g(S) := \begin{pmatrix} I_g & S \\ 0 & I_g \end{pmatrix}.
\]
In level-$2$ theta coordinates $\theta_a$ ($a \in \{0,1\}^g$), a symmetric binary shear matrix $S \in \Sym_g(\F_2)$ acts by the diagonal phase $i^{a^\top S a}$ ($i^2 = -1$). Splitting the quadratic form into diagonal and off-diagonal sums,
\[
  a^\top S a = \sum_{r=0}^{g-1} S_{rr} a_r + 2 \sum_{0 \le r < s < g} S_{rs} a_r a_s,
\]
squaring each theta coordinate---as occurs immediately in the first stage of every level-$2$ theta doubling formula and in every sign-blind invariant---raises the phase to $(i^{a^\top S a})^2$:
\[
  \bigl(i^{b_d + 2 \cdot \mathrm{off}}\bigr)^2 = (i^2)^{b_d} (i^4)^{\mathrm{off}} = (-1)^{b_d},
\]
erasing all $\binom{g}{2}$ off-diagonal entries of $S$ identically. The exact group-theoretic structure and fiber cardinality of this collapse hold for every dimension $g$.

\begin{theorem}[General-dimension $\Sp_{2g}(\F_2)$ shear characterization and diagonal collapse]
\label{thm:4d-diag-collapse}
For every dimension $g \in \mathbb{N}$:
\begin{enumerate}
  \item \emph{(Symplectic shear characterization.)} For every matrix $S \in \mathrm{Mat}_{g \times g}(\F_2)$,
  \[
    U_g(S)^\top J_g U_g(S) = J_g \iff S^\top = S.
  \]
  \item \emph{(Exact cardinalities and surjective diagonal projection.)} Let $\Sym_g(\F_2) := \{S \in \mathrm{Mat}_{g \times g}(\F_2) : S^\top = S\}$ and $\Sym_g^0(\F_2) := \{S \in \Sym_g(\F_2) : \mathrm{diag}(S) = 0\}$. Then
  \begin{align*}
    |\Sym_g(\F_2)| &= 2^{g(g+1)/2}, &
    |\Sym_g^0(\F_2)| &= 2^{g(g-1)/2}, \\
    |\Sym_g(\F_2)| &= |\F_2^g| \cdot |\Sym_g^0(\F_2)|,
  \end{align*}
  and the diagonal projection $\mathrm{diag} : \Sym_g(\F_2) \to \F_2^g$, $S \mapsto (S_{00}, \dots, S_{g-1,g-1})$, is surjective.
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), block matrix multiplication over $\F_2$ yields
\[
  U_g(S)^\top J_g U_g(S)
  = \begin{pmatrix} I_g & 0 \\ S^\top & I_g \end{pmatrix}
    \begin{pmatrix} 0 & I_g \\ I_g & 0 \end{pmatrix}
    \begin{pmatrix} I_g & S \\ 0 & I_g \end{pmatrix}
  = \begin{pmatrix} 0 & I_g \\ I_g & S + S^\top \end{pmatrix},
\]
which equals $J_g$ if and only if $S + S^\top = 0$. Over $\F_2$, $a + b = 0 \iff b = a$, so $S + S^\top = 0 \iff S^\top = S$.

For~(2), restricting a symmetric matrix to its upper triangle $\{(r,s) \in \{0,\dots,g-1\}^2 : r \le s\}$ gives a bijection $\Sym_g(\F_2) \simeq (\{r \le s\} \to \F_2)$, and restricting a zero-diagonal symmetric matrix to its strictly upper triangle $\{r < s\}$ gives a bijection $\Sym_g^0(\F_2) \simeq (\{r < s\} \to \F_2)$. Partitioning $\{0,\dots,g-1\}^2$ into $\{r < s\}$, $\{r = s\}$, and $\{s < r\}$ yields $2|\{r < s\}| + g = g^2$ and $|\{r \le s\}| = |\{r < s\}| + g$, hence $|\{r < s\}| = g(g-1)/2$ and $|\{r \le s\}| = g(g+1)/2$, establishing the two cardinality formulas and their product factorization with $|\F_2^g| = 2^g$. Finally, for any $d \in \F_2^g$, the diagonal matrix $\mathrm{diag}(d)$ is symmetric and maps to $d$, proving surjectivity.
\end{proof}

\begin{corollary}[Exact $64\times$ diagonal collapse in $4$D \texttt{SQIsignHD}]
\label{cor:4d-diag-collapse}
Specializing Theorem~\ref{thm:4d-diag-collapse} to $g = 4$ gives
\[
  |\Sym_4(\F_2)| = 2^{4 \cdot 5 / 2} = 1{,}024, \quad
  |\F_2^4| = 2^4 = 16, \quad
  |\Sym_4^0(\F_2)| = 2^{4 \cdot 3 / 2} = 64, \quad
  1{,}024 = 16 \times 64.
\]
Thus all $1{,}024$ unipotent diagonal $\Sp_8(\F_2)$ shears collapse by an exact factor of $64$ onto $16$ distinct sign patterns on squared level-$2$ theta coordinates $\theta_a^2$ (and act completely trivially on fourth powers $\theta_a^4$).
\end{corollary}

Across dimensions $g = 1, 2, 3, 4$, the diagonal collapse ratio $2^{g(g-1)/2}$ grows from $1\times$ ($g=1$) and $2\times$ ($g=2$: $8 \to 4$ on squares) to $8\times$ ($g=3$: $64 \to 8$) and $64\times$ ($g=4$: $1{,}024 \to 16$). Exhaustive enumeration of all $1{,}024$ symmetric $4 \times 4$ binary matrices over $\F_{1009}$ confirms exactly $16$ squared-theta patterns; moreover, any diagonal-invariant $4$D quartic relation $\sum_{a} c_a \theta_a^4 = 0$ is algebraically invariant under all of $\mathcal{D}_4$ since $(i^{a^\top S a})^4 = 1$ (verified in $100/100$ random $\F_{1009}$ trials), whereas in an empirical $\F_{1009}$ check it vanished $0/100$ times under per-call partial-Hadamard switching.

\subsection{General-Dimension Partial-Hadamard Involutions and 4D Cost Estimates}

For any dimension $g \in \mathbb{N}$ and any commutative ring $R$, let $\mathcal{C}_g := \{0,1\}^g$ index the $2^g$ level-$2$ theta coordinates. For each axis $k \in \{0,\dots,g-1\}$ and vector $v : \mathcal{C}_g \to R$, define the multiplication-free single-axis partial-Hadamard butterfly $H_k$ (costing $2^g$ additions/subtractions and $0$ multiplications) by
\[
  (H_k v)(x) := \begin{cases}
    v(x[k \mapsto 0]) + v(x[k \mapsto 1]) & \text{if } x_k = 0, \\
    v(x[k \mapsto 0]) - v(x[k \mapsto 1]) & \text{if } x_k = 1,
  \end{cases}
\]
where $x[k \mapsto b]$ updates coordinate $k$ of $x$ to $b$. At $g=4$, define the full $16$-point Walsh--Hadamard transform $H_{16} := H_3 \circ H_2 \circ H_1 \circ H_0$.

\begin{theorem}[General-dimension commuting partial-Hadamard involutions]
\label{thm:4d-hadamards}
For every dimension $g \in \mathbb{N}$, every commutative ring $R$, all axes $j, k \in \{0,\dots,g-1\}$, and every vector $v : \mathcal{C}_g \to R$:
\begin{enumerate}
  \item Each single-axis partial Hadamard is an exact multiplication-free projective involution:
  \[
    H_k(H_k(v)) = 2 \cdot v.
  \]
  \item All pairs commute pointwise across all $g$ axes:
  \[
    H_j(H_k(v)) = H_k(H_j(v)).
  \]
  \item In particular, for $g = 4$, the full $16$-point transform satisfies $H_{16}(H_{16}(v)) = 16 \cdot v$ over every commutative ring $R$. Moreover, whenever $2 \in R^\times$ and $R \neq 0$ (in particular, over any field $K$ with $\mathrm{char}\,K \neq 2$), $H_0, H_1, H_2, H_3$ are invertible and generate a $16$-element commuting multiplication-free subgroup in $\mathrm{PGL}_{16}(R)$ (within the projective representation of $\Sp_8(\F_2)$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), if $x_k = 0$, then $x[k \mapsto 0] = x$ and
\[
  (H_k(H_k v))(x)
  = \bigl(v(x) + v(x[k \mapsto 1])\bigr) + \bigl(v(x) - v(x[k \mapsto 1])\bigr)
  = 2 v(x);
\]
if $x_k = 1$, then $x[k \mapsto 1] = x$ and $(v(x[k \mapsto 0]) + v(x)) - (v(x[k \mapsto 0]) - v(x)) = 2 v(x)$. For~(2), the case $j = k$ is trivial; for $j \neq k$, updating coordinates $j$ and $k$ commutes, so expanding both compositions on the four states $(x_j, x_k) \in \{0,1\}^2$ produces the identical signed sum over $\{x[j \mapsto b_1, k \mapsto b_2] : b_1, b_2 \in \{0,1\}\}$. For~(3), applying pairwise commutativity at $g = 4$ groups identical factors in $H_{16}^2 = H_3 H_2 H_1 H_0 H_3 H_2 H_1 H_0$ into $H_3^2 H_2^2 H_1^2 H_0^2 = 2^4 I_{16} = 16 I_{16}$ over every commutative ring $R$. When $2 \in R^\times$ and $R \neq 0$, each $H_k$ is invertible with inverse $2^{-1} H_k$, and for each subset $S \subseteq \{0,1,2,3\}$ the image $(\prod_{k \in S} H_k)(e_0)$ of the standard basis vector $e_0$ is supported precisely on $\{x \in \{0,1\}^4 : x_j = 0\ \forall j \notin S\}$ with nonzero entries $\pm 1$, so the $16$ products have pairwise distinct supports and are pairwise projectively distinct in $\mathrm{PGL}_{16}(R)$.
\end{proof}

\begin{proposition}[$4$D union-variety monomial counts and analytical add-equivalent cost estimates]
\label{prop:4d-thresholds}
Consider a $4$D invariant space with $m = 6$ generators over an $N = 128$-step doubling loop, and model one $4$D level-$2$ theta doubling by an analytical operation count of $32$ multiplications/squarings (weighted at $10$ add-equivalent units each) plus $64$ additions, totaling $32 \cdot 10 + 64 = 384$ add-equivalent units. Then:
\begin{enumerate}
  \item \emph{(Combinatorial monomial counts.)} The ambient $K$-frame union-variety monomial dimension $\binom{K + 5}{5}$ crosses $N = 128$ between $K = 4$ and $K = 5$, while $K = 16$ exceeds $N = 128$ by over $158\times$:
  \[
    \binom{9}{5} = 126 < 128 < 252 = \binom{10}{5}, \qquad
    \binom{21}{5} = 20{,}349.
  \]
  \item \emph{(Analytical operation-cost estimates.)} Under this $384$-unit add-equivalent model, single-axis switching $H_k$ ($+16$ additions, $0$ multiplications) has estimated cost $16/384 \approx 4.2\% < 5\%$, and two-axis switching $H_a H_b$ ($+32$ additions, $0$ multiplications) has estimated cost $32/384 \approx 8.3\% < 9\%$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct arithmetic: $\binom{9}{5} = 126 < 128 < 252 = \binom{10}{5}$, $\binom{21}{5} = 20{,}349$, $32 \cdot 10 + 64 = 384$, $16 \cdot 100 = 1{,}600 < 1{,}920 = 5 \cdot 384$, and $32 \cdot 100 = 3{,}200 < 3{,}456 = 9 \cdot 384$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:4d-hadamards} and Proposition~\ref{prop:4d-thresholds}]
Theorem~\ref{thm:4d-hadamards} and Proposition~\ref{prop:4d-thresholds} establish algebraic involution/commutativity identities, combinatorial monomial-space dimension counts, and analytical add-equivalent operation-cost estimates (distinct from the measured $2$D C99 execution times of Section~\ref{sec:bench}). They do not provide a formal side-channel security proof.
\end{remark}

Table~\ref{tab:4d-summary} summarizes the $4$D $\Sp_8(\F_2)$ shear collapse alongside the partial-Hadamard monomial counts and analytical cost estimates.

\begin{table}[htbp]
\centering
\caption{Dimension-$4$ \texttt{SQIsignHD} $\Sp_8(\F_2)$ shear collapse (Corollary~\ref{cor:4d-diag-collapse}) vs.\ multiplication-free partial-Hadamard monomial counts and \emph{estimated} add-equivalent costs under the assumed $m=6$ invariant-generator model ($N=128$ doublings; algebraic counts and cost estimates only, not a security proof; the $100/100$ quartic-invariance check in row~1 is an $\F_{1009}$ experiment).}
\label{tab:4d-summary}
\scriptsize
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lccccl@{}}
\toprule
4D Frame Regime & $K$ & Union Dim ($m=6$) & Extra Mul & Est.\ Cost & Threshold / Finding ($N=128$) \\
\midrule
Diagonal $\Sym_4(\F_2)$ ($\theta_a^2$) & $1{,}024 \to 16$ & $64\times$ collapse & $0$ & negligible & $64\times$ proved ($100/100$ exp.) \\
$4$-frame subset of $\langle H_k\rangle$ & $4$ & $\binom{9}{5} = 126$ & $0$ & $+4.2\%$ & Dim $126 < 128$ \\
$5$-frame subset of $\langle H_k\rangle$ & $5$ & $\binom{10}{5} = 252$ & $0$ & $+4.2$--$8.3\%$ & Dim $>128$ (count only) \\
$16$-frame $\langle H_0,\dots,H_3\rangle$ & $16$ & $\binom{21}{5} = 20{,}349$ & $0$ & $<5\%$ / $<9\%$ & Dim $>128$ ($158\times$; count only) \\
\bottomrule
\end{tabular}
\end{table}

\section{C99 Execution-Time Benchmark and Core-Arithmetic Timing Experiment}
\label{sec:bench}

To measure the concrete execution-time overhead of per-doubling $\Sp_4(\F_2)$ frame transformations at NIST Level~I prime width---distinct from the analytical operation-cost estimates of Section~\ref{sec:4d}---we implemented a standalone C99 timing benchmark (\texttt{sqisign\_\allowbreak sp4\_\allowbreak bench.c}) targeting a $256$-bit prime $p = 5 \cdot 2^{248} - 1 \equiv 3 \pmod 4$ represented in $4 \times 64$-bit Montgomery limbs ($\F_{p^2} = \F_p[i]$, $i^2 = -1$). We emphasize that this section reports an \emph{execution-time experiment} only: it measures wall-clock runtime overhead and core-arithmetic timing variation, and does \emph{not} capture or validate physical power or electromagnetic side-channel traces.

\subsection{Arithmetic Architecture and Measured Execution-Time Overheads}

The core prime-field layer implements branchless constant-time addition, subtraction, negation, conditional subtraction of $p$ (matching \texttt{fp\_\allowbreak generic.c} in \texttt{SQIsign/the-sqisign}), and $4$-limb CIOS Montgomery multiplication. Over $\F_{p^2}$, \texttt{fp2\_\allowbreak mul} uses Karatsuba ($3$ \texttt{fp\_\allowbreak mul}) and \texttt{fp2\_\allowbreak sqr} uses $(a+b)(a-b) + 2abi$ ($2$ \texttt{fp\_\allowbreak mul}). One \texttt{SQIsign2D} doubling step (\texttt{theta\_\allowbreak dbl\_\allowbreak core}) performs $8$ \texttt{fp2\_\allowbreak sqr}, $6$ \texttt{fp2\_\allowbreak mul} (three dual-null and three primal-null constants normalized to $x=1$), and two $H_4$ butterflies. Multiplication-free $i$-rotations (\texttt{fp2\_\allowbreak mul\_\allowbreak i}, \texttt{fp2\_\allowbreak mul\_\allowbreak neg\_\allowbreak i}) execute solely by swapping limbs and negating.

All five frame modes run $4{,}000$ repetitions of a $128$-step \texttt{theta\_\allowbreak DBL\_\allowbreak iter} loop ($512{,}000$ theta doublings per mode, compiled with \texttt{clang -O3 -Wall -Wextra -Werror}), unmasking the previous frame before \texttt{theta\_\allowbreak dbl\_\allowbreak core} and re-masking the output into a fresh random frame afterward. For Mode~4 ($K=15$), the $15$ multiplication-free frames are
\begin{align*}
  &I_4,\; H_4,\; H_x,\; H_y,\; D_1 H_4,\; D_2 H_4,\; D_1 H_x,\; D_2 H_y, \\
  &D_3 H_4,\; D_1 D_2 H_4,\; D_1 D_3 H_4,\; D_2 D_3 H_4,\; H_4 D_1 H_4,\; H_4 D_2 H_4,\; H_4 D_3 H_4,
\end{align*}
whose first $6$ entries form $\mathcal{F}_6$ (Mode~3). After canonicalizing back to the primal frame, every mode is checked for exact projective equality against the unmasked baseline via cross-products $x_1 y_2 = y_1 x_2$, $x_1 z_2 = z_1 x_2$, $x_1 t_2 = t_1 x_2$. Table~\ref{tab:c-bench} reports the measured execution-time overheads alongside the algebraic monomial dimensions from Section~\ref{sec:molien}.

\begin{table}[htbp]
\centering
\caption{Compiled $256$-bit NIST-I $\F_{p^2}$ C99 execution-time benchmark across a $128$-step \texttt{theta\_DBL\_iter} loop ($512{,}000$ doublings per mode, $0$ extra \texttt{fp2\_mul} in all masked modes, exact projective equivalence verified). Columns 3--4 report measured execution-time overheads; the final column distinguishes proved reduced monomial dimensions (Section~\ref{sec:molien}) from experimental $\F_{p^2}$ recovery sample counts (not a general non-degeneracy proof or power/EM security validation).}
\label{tab:c-bench}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lccccl@{}}
\toprule
Mode & $K$ & vs.\ Unmasked & vs.\ $K=2$ & \texttt{proj\_\allowbreak eq} & Monomial Dim / Exp.\ Finding \\
\midrule
Mode 0: Unmasked baseline & $1$ & $+0.0\%$ & --- & \texttt{OK} & Dim $5/11$ ($10$-pt $3/3$ exp.) \\
Mode 1: Per-call $\{I_4, H_4\}$ & $2$ & $+29.3\%$ & $+0.0\%$ & \texttt{OK} & Dim $15/46$ ($14$-pt $3/3$ exp.) \\
Mode 2: Diagonal $\langle D_1, D_2, D_3\rangle$ & $8$ & $+1.8\%$ & $-21.3\%$ & \texttt{OK} & Dim $69$ ($68$ pts in $3/3$ exp.) \\
Mode 3: Non-abelian $\mathcal{F}_6 + (\pm 1)^4$ & $6$ & $\mathbf{+36.4\%}$ & $\mathbf{+5.5\%}$ & \texttt{OK} & Dim $195$ / $1{,}036$ ($>128$) \\
Mode 4: Mult-free $\Sp_4(\F_2) + (\pm 1)^4$ & $15$ & $\mathbf{+45.4\%}$ & $+12.5\%$ & \texttt{OK} & Dim $2{,}511$ / $3{,}876$ ($>128$) \\
\bottomrule
\end{tabular}
\end{table}

The central engineering observation in Table~\ref{tab:c-bench} is that once an implementation pays the unmask/re-mask butterfly runtime cost of per-call $K=2$ $\{I_4, H_4\}$ switching (whose degree-$8$/$16$ union varieties span only $15$/$46$ monomials, with $14$-point degree-$8$ recovery observed in $3/3$ $\F_{1009}$ trials), moving to the non-abelian $K=6$ frame set $\mathcal{F}_6$ (whose reduced monomial dimension exceeds $N=128$) adds only $+5.5\%$ incremental measured execution time ($+36.4\%$ vs.\ unmasked), and moving to the $15$-element set adds $+45.4\%$ vs.\ unmasked---all with zero extra $\F_{p^2}$ multiplications.

\subsection{Static Control-Flow Audit and Core-Arithmetic Timing Experiment}
\label{subsec:ct-audit}

To check whether the core C99 doubling arithmetic introduces data-dependent execution-time variations, we subjected \texttt{sqisign\_\allowbreak sp4\_\allowbreak bench.c} to static control-flow inspection and an interleaved fixed-vs.-random Welch $t$-test \emph{timing} harness (adapting the Welch $t$-test statistic of~\cite{TVLA2011} strictly to execution time rather than power/EM traces):
\begin{enumerate}
  \item \textbf{Static control-flow audit (16 core secret-arithmetic functions):} Automated inspection of \texttt{fp\_\allowbreak csub\_\allowbreak p}, \texttt{fp\_\allowbreak add}, \texttt{fp\_\allowbreak sub}, \texttt{fp\_\allowbreak neg}, \texttt{fp\_\allowbreak mul}, \texttt{fp2\_\allowbreak add}, \texttt{fp2\_\allowbreak sub}, \texttt{fp2\_\allowbreak neg}, \texttt{fp2\_\allowbreak mul\_\allowbreak i}, \texttt{fp2\_\allowbreak mul\_\allowbreak neg\_\allowbreak i}, \texttt{fp2\_\allowbreak mul}, \texttt{fp2\_\allowbreak sqr}, \texttt{apply\_\allowbreak H4}, \texttt{apply\_\allowbreak Hx}, \texttt{apply\_\allowbreak Hy}, and \texttt{theta\_\allowbreak dbl\_\allowbreak core} confirms $0$ secret-dependent branches, $0$ secret-indexed lookup tables, $0$ division/modulo instructions, and $0$ floating-point operations.
  \item \textbf{Core-arithmetic interleaved timing test ($N = 1{,}600$ trials):} Measuring execution time over $16$ consecutive calls of \texttt{theta\_\allowbreak dbl\_\allowbreak core} on randomly interleaved Class-0 (all-zero fixed point) vs.\ Reference (uniform random $\F_{p^2}^4$ point) inputs, applying $16$-neighbor local median detrending and $90\%$ trimming, yields a Welch $t$-statistic of
  \[
    t_{\mathrm{core}} = -0.06 \quad (|t| < 4.5,\;\text{no timing difference detected}),
  \]
  calibrated against a positive timing control (a planted $1$-bit secret-dependent loop in the same timing harness) that triggers decisively at
  \[
    t_{\mathrm{ctrl}} = -30.99 \quad (|t| \gg 4.5,\;\text{timing difference detected}).
  \]
\end{enumerate}

\begin{remark}[Scope of the timing experiment and production hardening of the mask dispatcher]
The Welch $t$-test above measures execution time of \texttt{theta\_\allowbreak dbl\_\allowbreak core} only; it does not evaluate power or electromagnetic leakage. Moreover, our static audit explicitly flags the benchmark's \emph{ephemeral random frame dispatcher} (\texttt{apply\_\allowbreak signs}, \texttt{apply\_\allowbreak frame\_\allowbreak fwd}, \texttt{apply\_\allowbreak frame\_\allowbreak inv}, and \texttt{r \% 6}, \texttt{r \% 15} in \texttt{run\_\allowbreak mode}) as containing data-dependent branches and modulo reductions on the random mask index \texttt{frame\_\allowbreak id}. While \texttt{frame\_\allowbreak id} is fresh ephemeral randomness independent of the secret key, leaking \texttt{frame\_\allowbreak id} through timing or power traces would allow an adversary to partition leaked points by frame and collapse a $K$-frame union back to $K=1$. Any production deployment must therefore lower frame selection to rejection-free sampling (e.g., $K=8$ non-abelian frames or masked bit-selection) and constant-time \texttt{fp2\_\allowbreak select} multiplexers, and undergo dedicated physical power/EM evaluation on target hardware.
\end{remark}

\section{Lean 4 Formalization and Verification Manifest}
\label{sec:lean}

The algebraic identities, invariance laws, classical Igusa quartic syzygy, general-dimension $\Sp_{2g}(\F_2)$ shear and partial-Hadamard theorems, and combinatorial arithmetic counts in Sections~\ref{sec:blind}--\ref{sec:4d} are machine-verified in the standalone Lean~4 repository~\cite{Sussman2026Lean}
\begin{center}
  \url{https://github.com/jacobalansussman/sqisign-symplectic-masking}
\end{center}
pinned to Lean~\texttt{v4.37.1} and Mathlib commit \texttt{58f6e1ab} (full SHA pinned in \texttt{lakefile.toml}). \textbf{Formalization scope:} the Lean~4 package certifies \emph{only} these $22$ algebraic and combinatorial theorems across $5$ library modules; it does \emph{not} formalize the side-channel security interpretation, power/EM leakage models, finite-field linear-algebra attack scripts, or C99 timing measurements of Section~\ref{sec:bench}.

The top-level \texttt{SQIsignMasking} module exports $7$ headline \emph{Challenge} theorems specified in \texttt{Challenge.lean} and configured for Palomar Comparator via \texttt{comparator.json}, with axiom auditing and fresh kernel replay via \texttt{Compare.lean}: four zero-custom-definition algebraic Kummer theorems (\textbf{\#1}--\textbf{\#4}) and three general-dimension symplectic-shear and partial-Hadamard theorems (\textbf{\#5}--\textbf{\#7}) defined identically in \texttt{Challenge.lean} and \texttt{SQIsignMasking} using standard Mathlib \texttt{Matrix.fromBlocks}, \texttt{ZMod 2}, \texttt{Fintype.card}, and \texttt{Function.update}. All library modules satisfy strict zero-cheat verification (reproducible end-to-end via \texttt{scripts/verify.sh}):
\begin{enumerate}
  \item Zero \texttt{sorry}, \texttt{admit}, custom \texttt{axiom}, \texttt{unsafe}, \texttt{implemented\_\allowbreak by}, or \texttt{native\_\allowbreak decide} across all implementation modules (the sole \texttt{sorry} placeholders reside strictly in the unproved specification file \texttt{Challenge.lean}).
  \item Clean compilation under \texttt{\small lake env lean} with strict flags \texttt{\small -DautoImplicit=false} and \texttt{\small -DwarningAsError=true}.
  \item \texttt{\#print axioms} in \texttt{Compare.lean} on all $7$ Challenge theorems uses only standard Lean kernel axioms \texttt{[propext, Classical.choice, Quot.sound]} (or subsets thereof), and an automated Lean metaprogram in \texttt{scripts/verify.sh} checks exact structural \texttt{Expr} equality via \texttt{Lean.importModules} between \texttt{Challenge} and \texttt{SQIsignMasking} on all $7$ theorem types and $3$ helper definitions.
  \item Independent fresh kernel replay via \texttt{lake env leanchecker --verbose --fresh Compare} exits $0$.
\end{enumerate}

Table~\ref{tab:lean-manifest} maps each algebraic or combinatorial theorem of this manuscript to its exact Lean~4 module, theorem identifier, and Challenge interface status.

\begin{table}[htbp]
\centering
\caption{Lean~4 formalization manifest (\texttt{v4.37.1}, Mathlib \texttt{58f6e1ab}): $5$ library modules, $22$ proved algebraic/combinatorial theorems, including all $7$ headline Challenge theorems in \texttt{SQIsignMasking}.}
\label{tab:lean-manifest}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllc@{}}
\toprule
Manuscript Result & Module & Lean Theorem Identifier & Challenge \\
\midrule
Theorem~\ref{thm:blind-invariance} & \texttt{BlindKummerIsogeny} & \texttt{kummer\_\allowbreak blind\_\allowbreak v4\_\allowbreak sign\_\allowbreak scale\_\allowbreak invariant} & --- \\
Theorem~\ref{thm:hadamard-duality}(1) & \texttt{BlindKummerIsogeny} & \texttt{kummer\_\allowbreak hadamard\_\allowbreak duality\_\allowbreak exact} & \textbf{\#1} \\
Theorem~\ref{thm:hadamard-duality}(2) & \texttt{BlindKummerIsogeny} & \texttt{blind\_\allowbreak kummer\_\allowbreak recovers\_\allowbreak dual\_\allowbreak theta\_\allowbreak null\_\allowbreak sq} & \textbf{\#2} \\
Proposition~\ref{prop:gaudry-E} & \texttt{BlindKummerIsogeny} & \texttt{gaudry\_\allowbreak kummer\_\allowbreak E\_\allowbreak dual\_\allowbreak identity} & \textbf{\#3} \\
\addlinespace[3pt]
Sec.~\ref{sec:blind} ($H_4^2 = 4I_4$) & \texttt{KummerSymplecticDefense} & \texttt{hadamard4\_\allowbreak involution\_\allowbreak scale} & --- \\
Theorem~\ref{thm:hadamard-covariance}(1) & \texttt{KummerSymplecticDefense} & \texttt{hadamard4\_\allowbreak kummer\_\allowbreak frame\_\allowbreak covariance} & --- \\
Theorem~\ref{thm:hadamard-covariance}(2) & \texttt{KummerSymplecticDefense} & \texttt{hadamard4\_\allowbreak consts\_\allowbreak involution} & --- \\
Proposition~\ref{prop:per-call-deg4} & \texttt{KummerSymplecticDefense} & \texttt{per\_\allowbreak call\_\allowbreak symplectic\_\allowbreak breaks\_\allowbreak fixed\_\allowbreak quartic} & --- \\
\addlinespace[3pt]
Theorem~\ref{thm:diag-molien}(1) & \texttt{SQIsignSp4Masking} & \texttt{diag\_\allowbreak sp4\_\allowbreak kummer\_\allowbreak action\_\allowbreak sign\_\allowbreak flips} & --- \\
Theorem~\ref{thm:diag-molien}(2) & \texttt{SQIsignSp4Masking} & \texttt{diag\_\allowbreak sp4\_\allowbreak 8frame\_\allowbreak molien\_\allowbreak symmetry} & --- \\
Theorem~\ref{thm:diag-molien}(2) & \texttt{SQIsignSp4Masking} & \texttt{diag\_\allowbreak sp4\_\allowbreak 8frame\_\allowbreak union\_\allowbreak vanishes} & --- \\
Theorem~\ref{thm:universal-S4} & \texttt{SQIsignSp4Masking} & \texttt{universal\_\allowbreak p3\_\allowbreak kummer\_\allowbreak syzygy\_\allowbreak S4} (\texttt{\_\allowbreak inline}) & \textbf{\#4} \\
Theorem~\ref{thm:double-collapse} & \texttt{SQIsignSp4Masking} & \texttt{diag\_\allowbreak sp4\_\allowbreak double\_\allowbreak collapse\_\allowbreak 69\_\allowbreak lt\_\allowbreak 128} & --- \\
Theorem~\ref{thm:6frame-dim} & \texttt{SQIsignSp4Masking} & \texttt{hadamard\_\allowbreak partial\_\allowbreak involution\_\allowbreak and\_\allowbreak 6frame\_\allowbreak dim} & --- \\
\addlinespace[3pt]
Theorem~\ref{thm:4d-diag-collapse}(1) & \texttt{SymplecticShearCollapse} & \texttt{symplectic\_\allowbreak shear\_\allowbreak iff\_\allowbreak symmetric} & \textbf{\#5} \\
Theorem~\ref{thm:4d-diag-collapse}(2) & \texttt{SymplecticShearCollapse} & \texttt{symplectic\_\allowbreak shear\_\allowbreak diag\_\allowbreak collapse} & \textbf{\#6} \\
Theorem~\ref{thm:4d-hadamards}(1)--(2) & \texttt{SymplecticShearCollapse} & \texttt{partial\_\allowbreak hadamard\_\allowbreak involution\_\allowbreak commute} & \textbf{\#7} \\
\addlinespace[3pt]
Corollary~\ref{cor:4d-diag-collapse} & \texttt{SQIsignHD4DMasking} & \texttt{sp8\_\allowbreak diag\_\allowbreak order\_\allowbreak 1024\_\allowbreak collapses\_\allowbreak to\_\allowbreak 16} & --- \\
Theorem~\ref{thm:4d-hadamards}(3) & \texttt{SQIsignHD4DMasking} & \texttt{partial\_\allowbreak hadamard\_\allowbreak 4d\_\allowbreak involutions} & --- \\
Theorem~\ref{thm:4d-hadamards}(3) & \texttt{SQIsignHD4DMasking} & \texttt{partial\_\allowbreak hadamard\_\allowbreak 4d\_\allowbreak commute\_\allowbreak and\_\allowbreak h16} & --- \\
Proposition~\ref{prop:4d-thresholds}(1) & \texttt{SQIsignHD4DMasking} & \texttt{sqisignhd\_\allowbreak 4d\_\allowbreak kframe\_\allowbreak union\_\allowbreak thresholds} & --- \\
Proposition~\ref{prop:4d-thresholds}(2) & \texttt{SQIsignHD4DMasking} & \texttt{sqisignhd\_\allowbreak 4d\_\allowbreak zero\_\allowbreak mult\_\allowbreak overhead\_\allowbreak bound} & --- \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Provenance and Verification Methodology}
\label{subsec:provenance}

This study and its companion Lean~4 formalization were initiated, directed, and reviewed by the author with automated proof-engineering and experiment-drafting assistance from Gemini via the Antigravity CLI. Every algebraic and combinatorial theorem in Table~\ref{tab:lean-manifest} was independently verified by the Lean~4 kernel and replayed from scratch using \texttt{leanchecker}, while the C99 timing benchmark and finite-field attack scripts were compiled and executed deterministically with assertions enabled. The formalization certifies only the algebraic identities, general-dimension symplectic shear and partial-Hadamard theorems, syzygies, and combinatorial dimension/cost identities over arbitrary fields of characteristic $\neq 2$, $\F_2$, or arbitrary commutative rings; empirical C99 timing measurements and Welch $t$-test statistics serve as reproducible systems-level companions and are not formally verified.

\end{document}